\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\eps}{\varepsilon}
\newcommand{\In}{\mathcal{I}}
\newcommand{\Out}{\mathcal{O}}
\newcommand{\xe}{x^{\mathrm e}}
\newcommand{\fe}{f^{\mathrm e}}
\newcommand{\Fe}{F^{\mathrm e}}
\newcommand{\hd}{\tau}
\newcommand{\tl}{\sigma}
\newcommand{\xb}{\bar x}
\newcommand{\inn}{\mathrm{in}}
\newcommand{\outt}{\mathrm{out}}
\newcommand{\lo}{\ell}
\newcommand{\up}{h}

\title{Free Flow Need Not Attract Every Trajectory in Acyclic Traffic Networks with First-In First-Out Junctions}
\hypersetup{pdftitle={Free Flow Need Not Attract Every Trajectory in Acyclic Traffic Networks with First-In First-Out Junctions},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study a compartmental traffic model in which every link has a demand and a supply function and every junction serves its traffic first in, first out, so that one full out-link blocks all traffic of the junction. If the constant demand of the network is strictly below all capacities, there is a unique free-flow equilibrium, and it is locally stable. Networks with a directed cycle are known for which it does not attract every trajectory. We show that a directed cycle is not needed. We give an explicit acyclic network with five links and a single diverge junction on which, for an open set of initial states, the queue on the entry link grows without bound, although every link has at least $5\%$ spare capacity. If the entry link has finite storage, the same network has a compact set of states that no trajectory leaves and that stays away from the equilibrium. Both statements are proved with outward-rounded interval arithmetic. A second acyclic network with two crossed diverges behaves in a similar way. In the positive direction, a finite system of linear inequalities at the junctions yields a separable Lyapunov function and global convergence, also if the splits change over time and converge. The system has a solution on every polytree, and for a bundle of parallel links we characterize exactly when it has one. Finally, every trajectory converges on networks that consist of a chain, a bundle of parallel links with proportional demand curves, and an exit link, for arbitrary supply functions. Part of the pointwise Lyapunov inequality is checked in Lean.
\end{abstract}

\section{Introduction}

Compartmental models of road traffic in the tradition of the cell transmission model describe a network by one ordinary differential equation per link. A link $l$ that holds $x_l$ vehicles can send at most its \emph{demand} $\varphi_l(x_l)$, which increases with $x_l$, and can accept at most its \emph{supply} $s_l(x_l)$, which does not increase with $x_l$. A rule at every junction fixes the flows between the links. Under the \emph{first-in first-out} (FIFO) rule the vehicles keep their turning ratios: if one out-link of a junction cannot accept its share, the whole junction slows down, and the other out-links receive less as well.

Let the demand at the entries be constant. If the flows that it induces are below the capacity of every link, the demand is called \emph{strictly feasible}, and there is an equilibrium $\xe$ in which no supply constraint is active, the \emph{free-flow equilibrium}. A natural question is whether the network always recovers, that is, whether every trajectory converges to $\xe$.

\paragraph{Known results.}
A general framework for such models is given in~\cite{src}. There the free-flow equilibrium is shown to be locally asymptotically stable for every junction rule in the framework, and globally asymptotically stable for the rules that make the system monotone. The FIFO rule is not monotone at a diverge junction. For this rule, a network with a directed cycle is described in~\cite{src} on which two cells at their jam density block each other for ever while the queue at the on-ramp grows without bound. Hence one cannot prove global asymptotic stability for general networks under the FIFO rule. The paper~\cite{src} also states that global stability can be extended to some non-monotone cases, and it names the extension to non-monotone dynamics as a direction for further research. Acyclic networks are not singled out there. Local stability together with an estimate of the basin of attraction is shown in~\cite{multi}, also for several commodities and for every junction rule that lets the demand pass in free flow. Global stability is named there as a direction for further research. For FIFO networks whose topology is a polytree, global asymptotic stability is proved in~\cite{poly} by embedding the system into a larger monotone one. An example with two parallel links is also given there, for which this method does not apply and simulations indicate global stability; Theorem~\ref{thm:diamond} below covers it. Sustained oscillations in a diverge-merge network whose demand exceeds the capacity of its exit link are described in~\cite{osc} for a kinematic wave model; in the present paper the demand is strictly below every capacity.

The blocking in the cyclic example needs the cycle: each of the two full cells waits for the other. In an acyclic network no such deadlock exists, since a link that leads out of the network always discharges. This suggests the question whether strict feasibility implies global convergence on acyclic networks.

\paragraph{Results.}
The answer is no, and one diverge junction is enough. The network $N_1$ in Figure~\ref{fig:net} has an entry link $e$ with demand $1$ that ends at $u$. Junction $u$ sends the share $0.02$ on link $a$ directly to $v$ and the share $0.98$ to $v$ through the links $b_1$ and $b_2$. Link $c$ leads from $v$ out of the network. The data are in Table~\ref{tab:n1}. All functions are $\varphi_l(x)=g_l(1-e^{-v_lx})$ and $s_l(x)=w_l(\xb_l-x)$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>={Stealth[length=2.4mm]},line width=.7pt,
 jn/.style={circle,draw,minimum size=6.5mm,inner sep=0pt},font=\small]
\node (s) at (-2.6,0) {};
\node[jn] (u) at (0,0) {$u$};
\node[jn] (p) at (3,-1.5) {$p$};
\node[jn] (v) at (6,0) {$v$};
\node (t) at (8.6,0) {};
\draw[->] (s) -- node[above=1pt]{$e$} node[below=1pt]{$d=1$} (u);
\draw[->] (u) to[bend left=22] node[above=1pt]{$a$, share $0.02$} (v);
\draw[->] (u) -- node[below left=0pt]{$b_1$, share $0.98$} (p);
\draw[->] (p) -- node[below right=0pt]{$b_2$} (v);
\draw[->] (v) -- node[above=1pt]{$c$} (t);
\end{tikzpicture}
\caption{The network $N_1$ of Theorem~\ref{thm:cex}. It is acyclic, and $u$ is its only junction with more than one out-link. The pair $b_1,b_2$ stores traffic; as long as $b_2$ holds many vehicles, the small link $a$ gets few vehicles through the merge at $v$, fills up, and blocks all of $u$.}
\label{fig:net}
\end{figure}

\begin{table}[t]
\centering
\begin{tabular}{lrrrrrrrr}
\toprule
link & $\beta$ & $\fe$ & $\kappa$ & $\rho$ & $v$ & $w$ & $\xe$ & $\xb$\\
\midrule
$e$ & & $1$ & $5$ & $2$ & $0.5$ & $0.15$ & $0.2107$ & $34.7196$\\
$a$ & $0.02$ & $0.02$ & $2.3$ & $1.03$ & $600$ & $0.022$ & $0.0009$ & $2.0968$\\
$b_1$ & $0.98$ & $0.98$ & $3$ & $1.6$ & $0.007$ & $0.24$ & $33.3736$ & $152.3685$\\
$b_2$ & $1$ & $0.98$ & $16$ & $1.45$ & $0.2$ & $0.6$ & $0.2203$ & $31.9837$\\
$c$ & $1$ & $1$ & $1.05$ & $1.15$ & $12$ & $0.058$ & $0.1468$ & $18.2732$\\
\bottomrule
\end{tabular}
\caption{Exact data of $N_1$: split $\beta_l$, equilibrium flow $\fe_l$, and $\kappa_l,\rho_l,v_l,w_l$. The capacity is $C_l=\kappa_l\fe_l$, and $g_l=\rho_lC_l$, $\xb_l=-\ln(1-1/\rho_l)/v_l+C_l/w_l$. The last two columns are rounded.}
\label{tab:n1}
\end{table}

\begin{theorem}[computer-assisted]\label{thm:cex}
On the network $N_1$ with demand $1$ every link has capacity at least $1.05\,\fe_l$, so the demand is strictly feasible. Let
\begin{align*}
B'=\bigl\{&x_a\in[0.64482125,0.64782125],\ x_{b_1}=37,\\
&x_{b_2}\in[0.37201593,0.38201593],\ x_c\in[0.16973902,0.16974102]\bigr\}.
\end{align*}
\begin{enumerate}
\item[(a)] \emph{Entry with unlimited storage} (the on-ramp of~\cite{src}: $s_e\equiv\infty$ and inflow always $1$). Every trajectory that starts with $x_e(0)\ge11$ and $(x_a,x_{b_1},x_{b_2},x_c)(0)\in B'$ satisfies $x_e(t)\to\infty$. More precisely, $x_e(t)\ge x_e(0)-10.1+0.5\,\lfloor t/126.47\rfloor$ for all $t\ge0$.
\item[(b)] \emph{Entry with finite storage} (inflow $\min(1,s_e(x_e))$). Every trajectory that starts in $B=\{x_e\in[18.2627,18.4027]\}\times B'$ is in $B$ again at some time in $(125.9,126.47)$. There is a compact set $S\supset B$ that no trajectory leaves, and $\max_l|x_l-\xe_l|>8$ for all $x\in S$.
\end{enumerate}
In both cases the free-flow equilibrium does not attract every trajectory.
\end{theorem}

Since solutions depend continuously on the initial state, statement (a) also holds, with other constants, for an open set of states; see Remark~\ref{rem:open}. Statement (a) is in the model of~\cite{src} without any change, and the two functions of every link are concave, as in the control part of~\cite{src}. Theorem~\ref{thm:cross} in Section~\ref{sec:cross} gives a second network, with two crossed diverges, on which one of two entry queues always stays long.

The other results are positive. We state them for finite storage or, where indicated, for entries with unlimited storage. Let $r_k=\varphi_k(x_k)/\fe_k$ be the demand ratio of link $k$, and let $h_k>1$ be its value at the smallest content at which the supply of $k$ has dropped to $\fe_k$.

\begin{theorem}[Lyapunov certificate]\label{thm:cert}
Let the network be acyclic, the demand strictly feasible and $\fe_l>0$ for every link. Suppose that every junction $v$ has a non-decreasing step function $P_v$ on $(0,\infty)$ with finitely many jumps, negative on $(0,1)$ and positive on $(1,\infty)$, such that at every junction $v$ with at least one out-link
\begin{align}
\sum_{l\in\Out_v}\beta_lP_{\hd(l)}(h_l-)&<P_v(1+),\label{c1}\\
\sum_{l\in\Out_v}\beta_lP_{\hd(l)}(0+)&>P_v(1-),\label{c2}\\
\beta_lP_{\hd(l)}(h_l+)+\sum_{l'\in\Out_v,\,l'\ne l}\beta_{l'}P_{\hd(l')}(0+)&>\sup P_v\qquad\text{for every }l\in\Out_v.\label{c3}
\end{align}
Here $\Out_v$ is the set of out-links of $v$, and $\hd(l)$ is the junction at the end of $l$. Then:
\begin{enumerate}
\item[(a)] The function $L(x)=\sum_k\int_{\xe_k}^{x_k}P_{\hd(k)}(\varphi_k(s)/\fe_k)\,ds$ does not increase along any trajectory, and $\xe$ is globally asymptotically stable. This also holds if some or all entries have unlimited storage.
\item[(b)] If all links have finite storage and the splits $\beta_l(t)>0$ are continuous in $t\ge0$ with $\sum_{l\in\Out_v}\beta_l(t)\le1$ and converge to limits $\beta_l>0$ that satisfy the assumptions above, then every trajectory converges to the free-flow equilibrium of the limit splits.
\end{enumerate}
\end{theorem}

Conditions \eqref{c1} to \eqref{c3} are finitely many strict linear inequalities in the levels of the functions $P_v$, so linear programming decides whether they can be met. Two classes can be treated by hand.

\begin{corollary}[polytrees]\label{cor:poly}
If the links that are not entries form a forest (as an undirected graph on the junctions, without parallel links), then \eqref{c1} to \eqref{c3} can be satisfied, and the conclusions of Theorem~\ref{thm:cert} hold.
\end{corollary}

\begin{corollary}[one bundle of parallel links]\label{cor:bundle}
Consider an entry link into $u$, parallel links $1,\dots,k$ from $u$ to $v$ with splits $\beta_i>0$, $\sum_i\beta_i=1$, and one link with split $1$ from $v$ out of the network. Functions $P$ as in Theorem~\ref{thm:cert} exist if and only if
\begin{equation}\label{eq:bundle}
\sum_{i=1}^k\beta_i\max_{j:\,h_j<h_i}\frac1{\beta_j}<1,\qquad\text{where the maximum over the empty set is }0.
\end{equation}
\end{corollary}

For two parallel links, \eqref{eq:bundle} says that $h_1=h_2$ or that the link with the larger ratio $h$ has the smaller split. If \eqref{eq:bundle} fails, the trajectories may still all converge, as the next theorem shows.

\begin{theorem}[proportional bundles]\label{thm:diamond}
Let a chain of links $e_1,\dots,e_n$, $n\ge1$, with demand $d>0$ on $e_1$ end at junction $u$, let parallel links $1,\dots,k$ lead from $u$ to $v$ with splits $\beta_i>0$, $\sum_i\beta_i=1$, and let one link $c$ lead from $v$ out of the network. All splits on the chain and on $c$ are $1$. All links have finite storage and the demand is strictly feasible. If $\varphi_i(x)=\beta_i\psi(x/\beta_i)$ for $i=1,\dots,k$ with one function $\psi$, then every trajectory converges to $\xe$. The supply functions of all links and the demand functions of the chain and of $c$ are arbitrary within the model.
\end{theorem}

\paragraph{Overview of the proofs.}
For Theorem~\ref{thm:cex} we enclose the trajectories that start in $B$ in boxes that move with time. The right-hand side of the system is monotone in every other coordinate, with a fixed sign, so on a face of a box it is largest at one known corner. It is therefore enough to compare one number per face with the speed of the face (Lemma~\ref{lem:box}). A computer program builds the moving boxes and verifies these comparisons with rigorous bounds on all rounding errors. After one period of about $126.2$ time units the boxes lie inside $B$, and the argument can be repeated. For (a) we use that $u$ is always blocked by $a$ or $b_1$ while the entry queue is long. The entry then does not influence the other links, and the program bounds the traffic that $u$ passes during one period. This is at least $0.5$ less than what arrives.

For Theorem~\ref{thm:cert} we regroup $\frac{d}{dt}L$ by junctions. If junction $v$ serves its in-links at the fraction $1/\lambda$ of their demand, an in-link sends more than its equilibrium flow exactly if its demand ratio exceeds $\lambda$. Since all in-links of $v$ use the same non-decreasing function $P_v$, the price of a vehicle can be compared with the single number $P_v(\lambda)$. What is left is the price of the out-links against this number, and \eqref{c1} to \eqref{c3} cover the three possible cases. For Theorem~\ref{thm:diamond}, every parallel link receives the same inflow per unit of split. In the sum of the chain content and the content per unit of split of one parallel link, the throughput of $u$ cancels, and the maximum of these sums does not increase on the limit set.

\paragraph{Scope.}
Theorem~\ref{thm:cex} concerns explicit networks. It does not say how large the set of initial states is from which the trajectories fail to converge, nor that the limit set is a periodic orbit. Theorem~\ref{thm:cert} is a sufficient condition. To our knowledge, Theorems~\ref{thm:cex} and~\ref{thm:cross} are the first examples of acyclic networks with FIFO junctions and strictly feasible constant demand on which free flow is not globally attractive.

\section{Model and basic facts}\label{sec:model}

\subsection{The model}
A finite directed acyclic multigraph has links and junctions. Link $l$ ends at the junction $\hd(l)$. It starts at the junction $\tl(l)$, unless it is an \emph{entry}, which has no start junction. We write $\In_v$ and $\Out_v$ for the sets of links into and out of $v$. A junction with $\Out_v=\emptyset$ is a \emph{sink}; links into a sink lead out of the network.

Link $l$ holds $x_l\in[0,\xb_l]$ vehicles. Its demand $\varphi_l$ is strictly increasing and Lipschitz with $\varphi_l(0)=0$. Its supply $s_l$ is non-increasing and Lipschitz with $s_l(\xb_l)=0$ and $s_l>0$ on $[0,\xb_l)$. So there is a unique \emph{critical content} $x^*_l$ with $\varphi_l(x_l^*)=s_l(x_l^*)$, and this common value $C_l=\max_x\min(\varphi_l(x),s_l(x))$ is the \emph{capacity}. The splits $\beta_l>0$ of the links that are not entries satisfy $\sum_{l\in\Out_v}\beta_l\le1$; if the sum is less than $1$, the rest leaves the network at $v$. Put
\[
D_v(x)=\sum_{k\in\In_v}\varphi_k(x_k),\qquad m_v(x)=\min_{l\in\Out_v}\frac{s_l(x_l)}{\beta_l},\qquad y_v=\min(D_v,m_v),
\]
with $m_v=\infty$ at a sink. The dynamics is
\begin{equation}\label{eq:ode}
\dot x_l=F_l(x)=\inn_l-\outt_l,\qquad \outt_k=\varphi_k(x_k)\,\frac{y_v}{D_v}\ (k\in\In_v),\qquad \inn_l=\beta_ly_{\tl(l)},
\end{equation}
where $\outt_k=0$ if $D_v=0$. An entry $r$ with demand $d_r\ge0$ has inflow $\inn_r=\min(d_r,s_r(x_r))$.

We also allow entries with \emph{unlimited storage}: then $x_r\in[0,\infty)$, $s_r\equiv\infty$, $\inn_r=d_r$, $C_r=\sup\varphi_r$ and $x_r^*=\infty$. Unless said otherwise, storage is finite.

The equilibrium flows are $\fe_r=d_r$ on entries and $\fe_l=\beta_l\Fe_{\tl(l)}$ otherwise, where $\Fe_v=\sum_{k\in\In_v}\fe_k$; this is a recursion along the acyclic graph. The demand is \emph{strictly feasible} if $\fe_l<C_l$ for every link. Then $\xe_l=\varphi_l^{-1}(\fe_l)<x_l^*$ is well defined and $s_l(\xe_l)\ge C_l>\fe_l$, so $\xe$ is an equilibrium, the free-flow equilibrium. If $\fe_l>0$, let
\[
\xi_l=\min\{x:s_l(x)\le\fe_l\}>x_l^*,\qquad h_l=\varphi_l(\xi_l)/\fe_l>1 .
\]
Since $s_l$ is continuous and non-increasing,
\begin{equation}\label{eq:heavy}
s_l(x_l)>\fe_l\iff x_l<\xi_l,\qquad\text{and}\qquad s_l(x_l)<\fe_l\ \Longrightarrow\ x_l>\xi_l .
\end{equation}

\subsection{Relation to the model of \texorpdfstring{\cite{src}}{[1]}}\label{sec:compare}
In~\cite{src} the demand functions are strictly increasing and the supply functions non-increasing, the jam density is $\sup\{\rho:s_i(\rho)>0\}$, and the capacity is $\max_\rho\min\{d_i(\rho),s_i(\rho)\}$. The flows between cells are $f_{ij}=\kappa_vR_{ij}d_i(\rho_i)$ under the FIFO rule, where $R$ is the matrix of turning preferences, whose rows sum to $1$, and $\kappa_v\in[0,1]$ is the largest number with $\kappa_v\sum_iR_{ik}d_i(\rho_i)\le s_k(\rho_k)$ for all cells $k$ that leave $v$. If all in-links of $v$ have the same turning preferences $R_{ik}=\beta_k$, then $\kappa_v=\min(1,m_v/D_v)$, so $\kappa_vD_v=y_v$, and this is exactly \eqref{eq:ode}. An off-ramp discharges at its demand, as our links into sinks do. The condition for a free-flow equilibrium is $(I-R^{\top})^{-1}\lambda<C$, which is our strict feasibility.

There are three differences. First, the turning preferences in~\cite{src} may depend on the in-link. We need them per junction in the positive results; in the counterexamples every diverge junction has a single in-link, so there is no difference. Secondly, in~\cite{src} the inflow of an on-ramp does not depend on the state, so an on-ramp has unlimited storage. This is the setting of Theorem~\ref{thm:cex}(a), and Theorem~\ref{thm:cert}(a) and Corollary~\ref{cor:poly} cover it. Finite entries, which turn traffic away when they are full, are used in~\cite{poly}, whose model is otherwise the same as ours. They are needed if one wants a compact state space. Thirdly, we assume Lipschitz functions and finite jam densities on all links that are not entries.

\subsection{Basic facts}
Let $X=\prod_l[0,\xb_l]$, with $[0,\infty)$ in place of $[0,\xb_r]$ for entries with unlimited storage.

\begin{lemma}\label{lem:lip}
The vector field $F$ is Lipschitz on $X$. From every state in $X$ there is a unique trajectory for all $t\ge0$, and it stays in $X$.
\end{lemma}
\begin{proof}
For $k\in\In_v$ we have $\outt_k=G(\varphi_k,D_v,m_v)$ with $G(a,D,m)=a\min(1,m/D)$ on $0\le a\le D$, $m\ge0$, and $G(0,0,m)=0$. Where $m\ge D$, $G=a$. Where $m<D$, the partial derivatives of $G=am/D$ are $m/D$, $-am/D^2$ and $a/D$, all of absolute value at most $1$. As $G$ is continuous on its convex domain, it is Lipschitz there. Its arguments are Lipschitz in $x$, and $\inn_l$ is built from sums and minima of Lipschitz functions. At a sink $\outt_k=\varphi_k$. So $F$ is Lipschitz.

If $x_l=0$, then $\outt_l=0$ and $\dot x_l\ge0$. If $x_l=\xb_l$, then $\inn_l\le s_l(\xb_l)=0$, because $\beta_ly_{\tl(l)}\le\beta_lm_{\tl(l)}\le s_l(x_l)$, and $\dot x_l\le0$. Hence $F$ points into the closed convex set $X$ or is tangent to it at every boundary point, and by Nagumo's theorem $X$ is forward invariant. An entry with unlimited storage satisfies $\dot x_r\le d_r$, so there is no blow-up in finite time.
\end{proof}

A bounded trajectory has a non-empty compact $\omega$-limit set $K$. Through every point of $K$ there is a solution that is defined for all $t\in\R$ and stays in $K$. We say that $K$ is \emph{invariant}.

\begin{lemma}\label{lem:back}
Let $x$ be a bounded solution in $X$ defined for all $t\in\R$, $l$ a link, $c>0$ and $a\in\R$. If $\dot x_l(t)\le-c$ whenever $x_l(t)\ge a$, then $x_l(t)\le a$ for all $t$. If $\dot x_l(t)\ge c$ whenever $x_l(t)\le a$, then $x_l(t)\ge a$ for all $t$.
\end{lemma}
\begin{proof}
Suppose $x_l(t_0)>a$ in the first case. Going back in time from $t_0$, $x_l$ increases at rate at least $c$ as long as it is at least $a$, so it never returns to $a$ and is unbounded as $t\to-\infty$, a contradiction. The second case is symmetric.
\end{proof}

This uniqueness and the local stability of $\xe$ are also shown in~\cite[Proposition~4.3.3]{thesis} for acyclic networks, in a closely related model. We include a proof.

\begin{lemma}\label{lem:uniq}
If the demand is strictly feasible, $\xe$ is the only equilibrium in $X$.
\end{lemma}
\begin{proof}
Let $x$ be an equilibrium and $g_k=\outt_k=\inn_k$. Since $\sum_{k\in\In_v}\outt_k=y_v$, we have $g_r\le d_r$ on entries and $g_l=\beta_l\sum_{k\in\In_{\tl(l)}}g_k$ otherwise, so $g\le\fe$ by induction along the graph. Next we show $x_k\le\xe_k$ for all $k\in\In_v$, by induction over the junctions in reverse topological order. Suppose it holds for all $l\in\Out_v$. Then $s_l(x_l)\ge s_l(\xe_l)>\fe_l$, so $m_v>\Fe_v\ge\sum_{k\in\In_v}g_k=y_v$ (and $m_v=\infty$ at a sink). Hence $y_v=D_v$, so $\varphi_k(x_k)=g_k\le\fe_k$ and $x_k\le\xe_k$ for $k\in\In_v$. Consequently $x\le\xe$, every entry has $s_r(x_r)\ge s_r(\xe_r)>d_r$ and $g_r=d_r$, which gives $g=\fe$. In every junction $y_v=D_v$, so $\varphi_k(x_k)=g_k=\fe_k$ and $x=\xe$.
\end{proof}

\section{One diverge junction: proof of Theorem~\ref{thm:cex}}\label{sec:cex}

\subsection{What happens on the orbit}
We first describe the motion as it appears in a numerical integration; nothing in this subsection is used in the proof. In $N_1$ with finite entry the trajectories from $B$ approach a periodic orbit of period about $126.19$. At $x_{b_1}=37$ link $b_2$ starts to fill, because $c$ passes at most its capacity $1.05$. For about $84$ time units $v$ passes $1.05$, and since the demand of $b_2$ grows with its content, link $a$ gets a small share of it. Link $a$ fills from $0.65$ to $1.66$. Above $1.19$ its supply is below its equilibrium flow $0.02$, and the throughput of $u$, which is $s_a(x_a)/0.02$, falls from $1.6$ to $0.49$. The entry queue first falls to about $8.4$ and then grows to more than $25$. Then the store in $b_2$ is used up. Since $u$ has been blocked for so long, $b_1$ has run low as well and delivers less than $1$, and $v$ passes between $0.77$ and $1.04$ for about $40$ time units. Meanwhile $a$ empties slowly, $u$ recovers, $b_1$ fills again, and the cycle repeats. The surplus $0.05$ of the first phase does not make up for the loss in the second. The mean outflow is $0.9944$, less than the demand $1$.

\subsection{Moving boxes}
For this section and the next, call a network \emph{simple} if for every link $i$ the sets
\begin{align*}
\mathcal P_i&=\{j\ne i:\ j\text{ enters }\tl(i),\text{ enters }\hd(i)\text{ or leaves }\hd(i)\},&
\mathcal N_i&=\{j\ne i:\ j\text{ leaves }\tl(i)\}
\end{align*}
are disjoint (if $i$ is an entry, $\mathcal N_i=\emptyset$ and no link enters $\tl(i)$). If $\hd(i)$ is a sink, we leave the links into $\hd(i)$ out of $\mathcal P_i$, since they do not influence $F_i$.

\begin{lemma}\label{lem:mono}
In a simple network, $F_i$ is non-decreasing in $x_j$ for $j\in\mathcal P_i$, non-increasing in $x_j$ for $j\in\mathcal N_i$, and does not depend on $x_j$ for any other $j\ne i$.
\end{lemma}
\begin{proof}
The inflow $\inn_i=\beta_i\min(D_{\tl(i)},m_{\tl(i)})$ does not decrease if the content of a link into $\tl(i)$ grows, as $\varphi_j$ is increasing, and does not increase if the content of another link out of $\tl(i)$ grows, as $s_j$ is non-increasing. For $w=\hd(i)$ not a sink, $\outt_i=\varphi_i\min(1,m_w/D_w)$ does not increase if $\varphi_k$ grows for another $k\in\In_w$, and does not increase if $m_w$ falls, that is, if the content of a link out of $w$ grows. By disjointness these effects are not mixed.
\end{proof}

The network $N_1$ is simple: the sets are $\mathcal P_e=\{a,b_1\}$; $\mathcal P_a=\{e,b_2,c\}$, $\mathcal N_a=\{b_1\}$; $\mathcal P_{b_1}=\{e,b_2\}$, $\mathcal N_{b_1}=\{a\}$; $\mathcal P_{b_2}=\{b_1,a,c\}$; $\mathcal P_c=\{a,b_2\}$; all others are empty. For a box $[\lo,\up]=\prod_j[\lo_j,\up_j]$ let $q^{i,+}$ be the corner with coordinate $\lo_j$ for $j\in\mathcal N_i$ and $\up_j$ otherwise, and $q^{i,-}$ the opposite corner. By Lemma~\ref{lem:mono}, the maximum of $F_i$ on the face $\{x_i=\up_i\}$ is $F_i(q^{i,+})$, and its minimum on the face $\{x_i=\lo_i\}$ is $F_i(q^{i,-})$.

\begin{lemma}\label{lem:box}
Let $\lo(t)\le\up(t)$ be $C^1$ on $[0,T]$ with $[\lo(t),\up(t)]\subset X$, and suppose that for all $i$ and $t$
\begin{equation}\label{eq:face}
F_i(q^{i,+}(t))\le\dot\up_i(t),\qquad F_i(q^{i,-}(t))\ge\dot\lo_i(t).
\end{equation}
Then every trajectory with $x(0)\in[\lo(0),\up(0)]$ satisfies $x(t)\in[\lo(t),\up(t)]$ for $t\in[0,T]$.
\end{lemma}
\begin{proof}
Let $\Lambda$ be a Lipschitz constant of $F$ on $X$ in the maximum norm. Let $\delta(t)=\max_i\max(x_i-\up_i,\lo_i-x_i,0)$, and let $\hat x$ be the coordinatewise projection of $x(t)$ to the box, so $\|x-\hat x\|_\infty=\delta$. If $\delta(t)>0$ is attained by $x_i-\up_i$, then $\hat x_i=\up_i$ and
\[
\dot x_i-\dot\up_i\le F_i(\hat x)+\Lambda\delta-\dot\up_i\le F_i(q^{i,+})-\dot\up_i+\Lambda\delta\le\Lambda\delta .
\]
The case $\lo_i-x_i$ is symmetric. So the upper right Dini derivative of $\delta$ is at most $\Lambda\delta$ wherever $\delta>0$. If $\delta$ were positive somewhere, there would be an interval $(t_0,t_1]$ with $\delta>0$ on it and $\delta(t_0)=0$, as $\delta$ is continuous and $\delta(0)=0$. Gronwall's inequality gives $\delta(t_1)\le\delta(t)e^{\Lambda(t_1-t)}\to0$ as $t\downarrow t_0$, a contradiction.
\end{proof}

The lemma is applied on consecutive time segments. At a breakpoint the box may be replaced by a larger one.

\subsection{The computation}\label{sec:comp}
The program works with the exact decimal data of Table~\ref{tab:n1}. All quantities are enclosed in intervals with double-precision end points.

\paragraph{Arithmetic.}
After each addition, subtraction, multiplication and division, which the IEEE~754 standard rounds to the nearest double, the lower end point is moved to the next smaller double and the upper one to the next larger double. The result contains the exact value. For $e^x$ with $x\le0$ no library function is used. For $-40\le x\le-2^{-60}$ put $r=x/64$, which is exact, and
\[
e^r=\sum_{k<18}\frac{r^k}{k!}+\frac{r^{18}}{18!}\,\theta,\qquad\theta\in[0,1],
\]
which is Taylor's formula with remainder. It is evaluated in nested form in interval arithmetic and squared six times. For $x<-40$ the interval $[0,2^{-57}]$ is used, and for $x>-2^{-60}$ the interval between the double below $1$ and $1$. The constants $g_l$ and $\xb_l$, which contain logarithms, are enclosed with $200$-bit interval arithmetic and then rounded outwards.

\paragraph{One segment.}
Given a box $[\lo,\up]$ at the beginning of a segment of length $T$, the faces move as
\[
\up_i(t)=\up_i+A_it+\tfrac12Q_it^2,\qquad \lo_i(t)=\lo_i+A'_it+\tfrac12Q'_it^2 .
\]
For every $i$ the function $\Phi(t)=F_i(q^{i,+}(t))$ is Lipschitz. The program computes an upper bound of $\Phi(0)$ and an upper bound of $\Phi'(t)$ that is valid for almost every $t\in[0,T]$. For the latter it carries along with each value an interval for the derivative. Sums, products, quotients and exponentials follow the usual rules. For $\min(\alpha,\alpha')$ it takes the derivative of the smaller function if the intervals for the values are disjoint, and the convex hull of both derivative intervals otherwise; this is correct since, where $\alpha$, $\alpha'$ and the minimum are all differentiable, the derivative of the minimum is that of $\alpha$ or of $\alpha'$. Then it verifies
\[
\Phi(0)\le A_i\qquad\text{and}\qquad\Phi'(t)\le Q_i\ \text{for almost every }t\in[0,T].
\]
So $\Phi(t)\le A_i+Q_it=\dot\up_i(t)$, which is the first half of \eqref{eq:face}. The lower faces are treated in the same way with reversed inequalities. The program also verifies $\lo_i(t)\le\up_i(t)$ on the segment and that the box lies in the interior of $X$. The next box is $[\lo(T),\up(T)]$, rounded outwards. How $A,A',Q,Q'$ and $T$ are chosen does not matter for the proof. (The program takes $T\le0.03$, and $T\le2\cdot10^{-4}$ near the return, and halves $T$ until the boxes widen by at most $5\cdot10^{-6}$ per unit of time through the slack in $Q$ and $Q'$. Where a side is shorter than $10^{-9}$, it increases $A_i$ and decreases $A_i'$ by $10^{-9}$.)

\paragraph{Sub-boxes and return.}
A single box widens too much over one period. Therefore $B$ is divided into $24\times24$ sub-boxes by equal subdivision of the intervals of $x_a$ and $x_{b_2}$. They cover $B$. From every sub-box a sequence of segments is computed. Let $T_1$ be the last breakpoint at which $\up_{b_1}<37$, and $T_2$ the first later breakpoint at which $\lo_{b_1}>37$. By Lemma~\ref{lem:box} every trajectory from the sub-box has $x_{b_1}(T_1)<37<x_{b_1}(T_2)$, so $x_{b_1}(\tau)=37$ for some $\tau\in(T_1,T_2)$. The program verifies that on all segments in $[T_1,T_2]$ the intervals of the other four coordinates lie in those of $B$. Hence $x(\tau)\in B$.

\paragraph{Results.}
The program verifies, for all $576$ sub-boxes (5\,489\,112 segments in total):
\begin{enumerate}
\item[(R1)] all verifications above succeed, and $125.9<T_1<T_2<126.47$;
\item[(R2)] every box of every segment has $x_e>8.27$, and every point $x$ of it satisfies $\max_l|x_l-\xe_l|>8$;
\item[(R3)] let $\mu(t)=\min\bigl(s_a(\lo_a(t))/0.02,\;s_{b_1}(\lo_{b_1}(t))/0.98\bigr)$; then
\[
T_1-\int_0^{T_2}\mu(t)\,dt\ \ge\ 0.5,\qquad\max_{0\le t\le T_2}\Bigl(\int_0^t\mu(s)\,ds-t\Bigr)\le10.1 ;
\]
\end{enumerate}
Strict feasibility is clear from Table~\ref{tab:n1}, since $\kappa_l\ge1.05$; at $x=-\ln(1-1/\rho_l)/v_l$ both $\varphi_l$ and $s_l$ equal $C_l$. In (R3) the integral is bounded on each segment by its length times an upper bound of $\mu$.

\subsection{Conclusion}
\begin{proof}[Proof of Theorem~\ref{thm:cex}(b)]
By (R1) every trajectory that starts in $B$ stays in the union $U$ of the boxes of all segments until a time $\tau\in(125.9,126.47)$ with $x(\tau)\in B$. Then $x(\tau)$ lies in one of the sub-boxes, and the argument repeats. The return times are bounded below, so the repetition covers all $t\ge0$, and the whole trajectory stays in $U$. Let $S$ be the closure of the union of all trajectories from $B$. The set $U$ is a finite union of compact boxes, so $S\subset U$ is compact. The union of the trajectories is forward invariant, and so is its closure, because solutions depend continuously on the initial state. By (R2), $\max_l|x_l-\xe_l|>8$ on $U$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cex}(a)]
Write $z=(x_a,x_{b_1},x_{b_2},x_c)$. Junction $u$ has the single in-link $e$, so $y_u=\min(\varphi_e(x_e),m_u(z))$ with $m_u(z)=\min(s_a(x_a)/0.02,s_{b_1}(x_{b_1})/0.98)$. Always $m_u\le s_a(0)/0.02<2.307$, and $\varphi_e(x_e)\ge10(1-e^{-0.265})>2.32$ if $x_e\ge0.53$. So
\begin{equation}\label{eq:decouple}
x_e\ge0.53\quad\Longrightarrow\quad y_u=m_u(z).
\end{equation}
Let $\dot z=H(z)$ be the system for the four links $a,b_1,b_2,c$ that arises from \eqref{eq:ode} if $y_u$ is replaced by $m_u(z)$. It is the system for a large constant $x_e$, so Lemmas~\ref{lem:lip}, \ref{lem:mono} and \ref{lem:box} apply to it. On all boxes of the computation $x_e>8$, so $F_a,F_{b_1},F_{b_2},F_c$ at the corners agree with $H$ by \eqref{eq:decouple}. Hence the boxes without their $x_e$-coordinate satisfy \eqref{eq:face} for $H$. So every solution $z$ of $\dot z=H(z)$ with $z(0)\in B'$ stays in these boxes until a time $\tau_1\in(T_1,T_2)$ with $z(\tau_1)\in B'$, and the argument repeats, with return times $0=\tau_0<\tau_1<\tau_2<\cdots$ and $\tau_{j+1}-\tau_j<126.47$.

Given $x_e(0)\ge11$, define $x_e(t)=x_e(0)+t-\int_0^tm_u(z(s))\,ds$. Supplies are decreasing, so $0\le m_u(z)\le\mu$ along the boxes of each round. By (R3),
\[
x_e(\tau_{j+1})-x_e(\tau_j)\ge T_1-\int_0^{T_2}\mu\,dt\ge0.5,\qquad
x_e(t)\ge x_e(\tau_j)-10.1\quad(\tau_j\le t\le\tau_{j+1}),
\]
where $T_1,T_2,\mu$ belong to the sub-box that contains $z(\tau_j)$. Consequently $x_e(t)\ge x_e(0)-10.1+0.5\,j$ on $[\tau_j,\tau_{j+1}]$, and $j\ge\lfloor t/126.47\rfloor$ there. In particular $x_e\ge0.9>0.53$ at all times, so by \eqref{eq:decouple} $m_u(z(t))$ is the throughput of $u$ in the full system. Therefore $(x_e,z)$ solves \eqref{eq:ode} with an entry of unlimited storage, and by uniqueness it is the trajectory from the given initial state.
\end{proof}

\begin{remark}\label{rem:open}
In (a) the initial set can be taken open. The content $x_{b_1}$ passes $37$ upwards on $B'$: there $m_u\ge s_a(0.648)/0.02>1.59$, as $s_{b_1}(37)/0.98>28$, so $\dot x_{b_1}\ge0.98\cdot1.59-\varphi_{b_1}(37)>1.55-1.08>0$. For $z^0$ in the relative interior of $B'$ the solutions from all $z$ near $z^0$ therefore meet $B'$ after a short time, forwards or backwards. In the backward case, the solution from $z$ has just left $B'$ and returns to it after one further round. The entry content changes by a bounded amount until then, so $x_e(t)\to\infty$ for all initial states with $z$ near $z^0$ and $x_e(0)$ large enough.
\end{remark}

\begin{remark}
The free-flow equilibrium of $N_1$ is locally asymptotically stable by~\cite[Proposition~1]{src}. So at least two kinds of long-term behaviour exist for the same demand, and which one occurs depends on the initial state.
\end{remark}

\section{Two crossed diverges}\label{sec:cross}

The second network $N_2$ has larger losses and a symmetry. Two entries $e_1,e_2$ with demand $1$ end at $u_1$ and $u_2$. Junction $u_1$ sends the share $0.1$ on link $a_1$ to $v_1$ and the share $0.9$ on $b_1$ to $v_2$; junction $u_2$ sends $0.1$ on $a_2$ to $v_2$ and $0.9$ on $b_2$ to $v_1$. Links $c_1$ and $c_2$ lead from $v_1$ and $v_2$ out of the network. With $\varphi_l(x)=g_l(1-e^{-v_lx})$ and $s_l(x)=w_l(\xb_l-x)$ the data are as follows.

\begin{center}
\begin{tabular}{lrrrlrr}
\toprule
links & $g$ & $v$ & $w$ & $\xb$ & $\fe$ & capacity\\
\midrule
$e_1,e_2$ & $6$ & $1$ & $1$ & $8$ & $1$ & $5.505$\\
$a_1,a_2$ & $0.12995$ & $3$ & $0.1$ & $-\frac13\ln(1-\frac1{1.13})+1.15$ & $0.1$ & $0.115$\\
$b_1,b_2$ & $14$ & $1$ & $2$ & $8$ & $0.9$ & $12.054$\\
$c_1,c_2$ & $3$ & $1$ & $1$ & $-\ln(1-\frac{1.05}3)+1.05$ & $1$ & $1.05$\\
\bottomrule
\end{tabular}
\end{center}
The capacities of $e_i$ and $b_i$ are rounded.

\begin{theorem}[computer-assisted]\label{thm:cross}
On $N_2$ with finite storage the demand is strictly feasible, and there is a compact set of states that no trajectory leaves and on which $\max(x_{e_1},x_{e_2})>1$, while $\xe_{e_1}=\xe_{e_2}=\ln(6/5)<0.1824$. Every state of this set has distance at least $3.69$ from $\xe$ in the maximum norm.
\end{theorem}
\begin{proof}
The network is simple, as the definition shows: the other link into $\hd(i)$ and the other link out of $\tl(i)$ are always different. The map $\pi$ that exchanges the indices $1$ and $2$ preserves the network and the data, so it maps trajectories to trajectories. Let $\Sigma$ be the box
\begin{center}
\begin{tabular}{lll}
$x_{e_1}=0.4$, & $x_{e_2}\in[7.73477,7.73717]$, & $x_{a_1}\in[0.72088,0.72094]$,\\
$x_{b_1}\in[0.58300,0.58690]$, & $x_{a_2}\in[1.61050,1.61275]$, & $x_{b_2}\in[0.01674,0.01691]$,\\
$x_{c_1}\in[0.12370,0.12453]$, & $x_{c_2}\in[0.43077,0.43080]$.
\end{tabular}
\end{center}
The method of Section~\ref{sec:comp}, applied to the single box $\Sigma$ with $T\le0.02$ and with the exponential function from a multiple-precision interval library, rounded outwards once more, gives about $18\,500$ segments with the following properties. Let $T_1$ be the last breakpoint with $\lo_{e_2}>0.4$ and $T_2$ the first with $\up_{e_2}<0.4$. Then $70.80<T_1<T_2<70.85$, and on the segments in $[T_1,T_2]$ the interval of every coordinate other than $x_{e_2}$ lies in the corresponding interval of $\pi(\Sigma)$. On every segment $\max(\lo_{e_1},\lo_{e_2})>1$, and the smallest value of $\max(\lo_{e_1},\lo_{e_2})-0.1824$ is at least $3.69$.

So every trajectory from $\Sigma$ meets $\{x_{e_2}=0.4\}$ inside $\pi(\Sigma)$ at some time in $(70.80,70.85)$. By symmetry every trajectory from $\pi(\Sigma)$ then meets $\Sigma$ after a time in the same interval. The closure of the union of all trajectories from $\Sigma\cup\pi(\Sigma)$ has the required properties, by the argument in the proof of Theorem~\ref{thm:cex}(b).
\end{proof}

In a numerical integration, the trajectory that starts at $\xe$ except for a full first entry approaches a periodic orbit of period $141.66$, on which $1.718$ vehicles per unit of time leave the network, while the demand is $2$. So $14\%$ of the demand is turned away. While the queue of one entry discharges, its large branch almost fills the merge that it shares with the small branch of the other entry. That small branch fills up and blocks the other diverge until the first queue is gone, and then the roles change.

\section{A Lyapunov certificate}\label{sec:cert}

\subsection{Proof of Theorem~\ref{thm:cert}(a)}
For a link $k$ with $v=\hd(k)$ let $p_k=P_v(r_k)$ with $r_k=\varphi_k(x_k)/\fe_k$, which increases strictly in $x_k$ and equals $1$ at $\xe_k$. At a jump of $P_v$ we let $p_k$ be any number between the one-sided limits, and $P_v(0)=P_v(0+)$. Let $L_k(x_k)=\int_{\xe_k}^{x_k}P_v(\varphi_k(s)/\fe_k)\,ds$. This function is convex, non-negative, and zero only at $\xe_k$, and $L=\sum_kL_k$.

\emph{Step 1 (derivative).} The functions $L_k$ are Lipschitz and piecewise $C^1$, so $L(x(t))$ is locally absolutely continuous. We claim that for almost every $t$
\begin{equation}\label{eq:dL}
\tfrac{d}{dt}L(x(t))=\sum_kp_kF_k(x(t))\qquad\text{for every admissible choice of the }p_k\text{ at jumps.}
\end{equation}
This is clear if no $r_k$ is at a jump. Let $\zeta$ be one of the finitely many contents at which $P_{\hd(k)}(r_k)$ jumps. Almost every $t$ with $x_k(t)=\zeta$ is an accumulation point of such times, so $\dot x_k(t)=0$. Then $|L_k(x_k(t+\eta))-L_k(\zeta)|\le\mathrm{const}\cdot|x_k(t+\eta)-\zeta|=o(\eta)$, so the derivative of $L_k(x_k)$ is $0=p_kF_k$ for any $p_k$.

It therefore suffices to show $\sum_kp_kF_k(x)\le0$ for every state and every admissible choice.

\emph{Step 2 (regrouping).} Let $\epsilon_k=\outt_k-\fe_k$ and $E_v=\sum_{k\in\In_v}\epsilon_k=y_v-\Fe_v$. For links that are not entries $\inn_l-\fe_l=\beta_lE_{\tl(l)}$. Hence
\[
\sum_kp_kF_k=\sum_{r\text{ entry}}p_r(\inn_r-d_r)+\sum_vT_v,\qquad T_v=q_vE_v-\sum_{k\in\In_v}p_k\epsilon_k,\qquad q_v=\sum_{l\in\Out_v}\beta_lp_l .
\]
The entry terms are at most $0$: if $\inn_r<d_r$, then $s_r(x_r)<d_r<C_r$, so $x_r>x_r^*>\xe_r$ and $p_r>0$. For unlimited storage they vanish.

\emph{Step 3 (pivot).} Let $\lambda=D_v/y_v\in[1,\infty)$ if $y_v>0$, $\lambda=1$ if $D_v=0$, and $\lambda=\infty$ if $y_v=0<D_v$. Then $\epsilon_k=\fe_k(r_k/\lambda-1)$, where $r_k/\infty=0$. So $\epsilon_k>0$ if $r_k>\lambda$, and $\epsilon_k<0$ if $r_k<\lambda$. Let $P^\circ$ be any number in $[P_v(\lambda-),P_v(\lambda+)]$, and $P^\circ=\sup P_v$ if $\lambda=\infty$. As $P_v$ is non-decreasing, $p_k\ge P^\circ$ if $r_k>\lambda$ and $p_k\le P^\circ$ if $r_k<\lambda$. So $(p_k-P^\circ)\epsilon_k\ge0$ for all $k\in\In_v$, and
\begin{equation}\label{eq:pivot}
T_v=(q_v-P^\circ)E_v-\sum_{k\in\In_v}(p_k-P^\circ)\epsilon_k\le(q_v-P^\circ)E_v .
\end{equation}

\emph{Step 4 (cases).} If $v$ is a sink, then $y_v=D_v$, $\lambda=1$ and $q_v=0$. So $T_v=-\sum_kp_k\epsilon_k\le0$ by \eqref{eq:pivot} with $P^\circ=0$, and $T_v=0$ only if $x_k=\xe_k$ for all $k\in\In_v$, because $p_k\epsilon_k>0$ for $r_k\ne1$. Let $v$ have out-links.
\begin{itemize}
\item \emph{$E_v>0$.} Then $m_v\ge y_v>\Fe_v$, so $s_l(x_l)>\beta_l\Fe_v=\fe_l$ for every $l\in\Out_v$. By \eqref{eq:heavy}, $r_l<h_l$ and $p_l\le P_{\hd(l)}(h_l-)$. By \eqref{c1}, $q_v<P_v(1+)\le P_v(\lambda+)=:P^\circ$, and \eqref{eq:pivot} gives $T_v<0$.
\item \emph{$E_v<0$ and $y_v=D_v$.} Then $\lambda=1$. With $P^\circ=P_v(1-)$, \eqref{c2} gives $q_v>P^\circ$, so $T_v<0$.
\item \emph{$E_v<0$ and $y_v=m_v<D_v$.} Let $l$ attain the minimum in $m_v$. Then $s_l(x_l)=\beta_ly_v<\beta_l\Fe_v=\fe_l$, so $r_l>h_l$ by \eqref{eq:heavy} and $p_l\ge P_{\hd(l)}(h_l+)$. The other out-links have $p_{l'}\ge P_{\hd(l')}(0+)$. By \eqref{c3}, $q_v>\sup P_v\ge P^\circ$, so $T_v<0$.
\item \emph{$E_v=0$.} Then $T_v\le0$ by \eqref{eq:pivot}.
\end{itemize}
So $\frac{d}{dt}L\le0$ almost everywhere, and $L$ does not increase. Moreover, if $\sum_kp_kF_k=0$ for an admissible choice, then $E_v=0$ at every junction with out-links, and $x_k=\xe_k$ for every link $k$ into a sink.

\emph{Step 5 (convergence).} For an entry with unlimited storage $L_r(x_r)\to\infty$ as $x_r\to\infty$, since $P_{\hd(r)}$ is positive and non-decreasing on $(1,\infty)$. So every trajectory is bounded. Let $K$ be a non-empty compact invariant set on which $L$ is constant, and let $x$ be a solution in $K$ defined on $\R$. By \eqref{eq:dL} and Step~4, for almost every $t$ we have $E_v=0$ at all junctions with out-links and $x_k=\xe_k$ on links into sinks. By continuity this holds for all $t$. We show $x_k\equiv\xe_k$ for the links into $v$, in reverse topological order of $v$. Let $v$ have out-links, all of which are at $\xe$ for all times. Then $s_l(\xe_l)>\fe_l$ for $l\in\Out_v$ gives $m_v>\Fe_v=y_v$, so $y_v=D_v$ and $\outt_k=\varphi_k(x_k)$ for $k\in\In_v$. If $k$ is not an entry, $\inn_k=\fe_k$, because $E_{\tl(k)}=0$; if it is, $\inn_k\le\fe_k$, with equality if $x_k<\xe_k$, as then $s_k(x_k)\ge C_k>d_k$. So for $a>\xe_k$ we have $\dot x_k\le\fe_k-\varphi_k(a)<0$ whenever $x_k\ge a$, and for $a<\xe_k$ we have $\dot x_k\ge\fe_k-\varphi_k(a)>0$ whenever $x_k\le a$. Lemma~\ref{lem:back} gives $x_k\equiv\xe_k$. Hence $K=\{\xe\}$.

The function $L$ is continuous, non-increasing and bounded below along a trajectory, so it is constant on the $\omega$-limit set, which is therefore $\{\xe\}$. So every trajectory converges to $\xe$. Since $L$ is continuous, does not increase, vanishes only at $\xe$ and has compact sublevel sets, $\xe$ is also stable. This proves (a).\qed

\subsection{Proof of Theorem~\ref{thm:cert}(b)}
First we note that under the assumptions of (a) with finite storage, \emph{every} non-empty compact invariant set $K'$ equals $\{\xe\}$. Let $x$ be a solution in $K'$ defined on $\R$. Its $\alpha$- and $\omega$-limit sets are non-empty, compact and invariant, and $L$ is constant on each of them because it is monotone along $x$. By Step~5 both are $\{\xe\}$. So $L(x(t))\to0$ for $t\to-\infty$ and for $t\to\infty$, and as $L$ is non-increasing and non-negative, $L(x(t))\equiv0$ and $x\equiv\xe$.

Now let the splits depend on time and write $F(x;\beta)$ for the vector field. On each compact set of splits with positive entries, $F$ is continuous in $(x,\beta)$ and Lipschitz in $x$ with a common constant, by the proof of Lemma~\ref{lem:lip}. So trajectories exist, are unique and stay in $X$. Moreover $F(\cdot;\beta(t))\to F(\cdot;\beta)$ uniformly on the compact set $X$ as $t\to\infty$. Let $K'$ be the $\omega$-limit set of a trajectory $x$, which is non-empty and compact, and let $x(t_n)\to z\in K'$ with $t_n\to\infty$. The functions $t\mapsto x(t_n+t)$, defined for $t\ge-t_n$, are uniformly bounded and uniformly Lipschitz. By the theorem of Arzel\`a and Ascoli a subsequence converges locally uniformly on $\R$ to a function $\tilde x$ with $\tilde x(0)=z$ and values in $K'$. Passing to the limit in the integral equation shows that $\tilde x$ solves the system with the limit splits. So $K'$ is a compact invariant set of the limit system, $K'=\{\xe\}$, and $x(t)\to\xe$.\qed

\subsection{Polytrees: proof of Corollary~\ref{cor:poly}}
Put $P_v=-a_v$ on $(0,1)$ with $a_v=1$ at sinks and $a_v=1+\sum_{l\in\Out_v}\beta_la_{\hd(l)}$ otherwise. This is well defined as the graph is acyclic, and it gives \eqref{c2}. On $(1,\infty)$, order the $n_v$ in-links of $v$ that are not entries by their ratios $h_k$, and let $i(k)\in\{1,\dots,n_v\}$ be the position of $k$. Let $P_v$ have the level $c^v_0$ between $1$ and the smallest ratio, $c^v_i$ between the $i$-th and the $(i+1)$-st, and $c^v_{n_v}$ above the largest, with $0<c_0^v<c_1^v<\dots<c^v_{n_v}$. If ratios coincide, the levels in between are not taken. In any case $P_{\hd(l)}(h_l-)\le c^{\hd(l)}_{i(l)-1}$ and $P_{\hd(l)}(h_l+)\ge c^{\hd(l)}_{i(l)}$. So \eqref{c1} and \eqref{c3} follow if for every link $l$ from $u$ to $w$
\begin{equation}\label{eq:levels}
c^u_0>|\Out_u|\,\beta_l\,c^w_{i(l)-1},\qquad c^w_{i(l)}>\frac{1}{\beta_l}\Bigl(c^u_{n_u}+\sum_{l'\in\Out_u}\beta_{l'}a_{\hd(l')}\Bigr).
\end{equation}
Each of these inequalities, and each inequality $c^v_i>c^v_{i-1}$, bounds one level from below by an increasing function of another one. Let $\Gamma$ be the directed graph on the levels with an arc from each level to the levels that it bounds. It has the \emph{inner arcs} $c^v_{i-1}\to c^v_i$, and for every link $l$ from $u$ to $w$ that is not an entry the two \emph{outer arcs}
\[
c^w_{i(l)-1}\to c^u_0\quad\text{(backwards along $l$)},\qquad c^u_{n_u}\to c^w_{i(l)}\quad\text{(forwards along $l$)}.
\]
If $\Gamma$ has no directed cycle, we can choose the levels one after the other in a topological order of $\Gamma$, each positive and large enough for all its lower bounds.

Suppose $\Gamma$ has a closed directed walk of positive length, and take one with the smallest number of outer arcs. If there is no such arc, the walk stays at one junction and the index $i$ increases with every step, which is impossible. Otherwise the junctions visited form a closed walk of positive length in a forest. A closed walk in a forest turns back somewhere: at a visited junction of largest distance from a fixed visited junction, it arrives and leaves along the same link $l$, from $u$ to $w$ say. In between, the walk uses only arcs within that junction, which increase the index. If the junction is $w$, the walk arrives at $c^w_{i(l)}$ and leaves from $c^w_{i(l)-1}$, which is impossible. So it is $u$. The walk leaves $w$ at $c^w_{i(l)-1}$ and comes back to $w$ at $c^w_{i(l)}$. We replace this part by the arc $c^w_{i(l)-1}\to c^w_{i(l)}$ and get a closed directed walk of positive length with two fewer outer arcs, a contradiction. So $\Gamma$ has no directed cycle.\qed

\subsection{Parallel links: proof of Corollary~\ref{cor:bundle}}
\emph{Necessity.} Let functions $P$ as in Theorem~\ref{thm:cert} exist, and let $M=\sup P_u>0$. Condition \eqref{c3} at $u$ and $P_v(0+)<0$ give $\beta_jP_v(h_j+)>M$ for every $j$. If $h_j<h_i$, then $P_v(h_i-)\ge P_v(h_j+)>M/\beta_j$. If no such $j$ exists, we use $P_v(h_i-)>0$, which holds as $h_i>1$. By \eqref{c1} at $u$,
\[
M\sum_{i}\beta_i\max_{j:h_j<h_i}\frac1{\beta_j}\le\sum_i\beta_iP_v(h_i-)<P_u(1+)\le M .
\]
\emph{Sufficiency.} Let $\theta<1$ be the left side of \eqref{eq:bundle}, let $\eps\in(0,1)$ and let $z$ be the sink at the end of the exit link $c$. Define
\begin{align*}
&P_u=-2\eps\text{ on }(0,1),& &P_u=1\text{ on }(1,\infty),\\
&P_v=-\eps\text{ on }(0,1),& &P_v(\rho)=\max\Bigl(\eps,\ (1+2\eps)\max_{j:h_j<\rho}\frac1{\beta_j}\Bigr)\text{ for }\rho>1,\\
&P_z=-\eps/2\text{ on }(0,1),& &P_z=\eps/2\text{ on }(1,h_c),\qquad P_z=2\sup P_v\text{ on }(h_c,\infty).
\end{align*}
These are non-decreasing step functions with the required signs. At $v$, whose only out-link $c$ has split $1$, the conditions read $\eps/2<\eps$, $-\eps/2>-\eps$ and $2\sup P_v>\sup P_v$. At $u$, \eqref{c2} reads $-\eps>-2\eps$. In \eqref{c3} the left side is at least $(1+2\eps)-\eps>1$. In \eqref{c1} the left side is at most $\eps+(1+2\eps)\theta$, which is less than $1$ for small $\eps$.\qed

\section{Proportional bundles: proof of Theorem~\ref{thm:diamond}}\label{sec:diamond}

Let $u_i=x_i/\beta_i$ be the content of link $i$ per unit of split, $z_i=\varphi_i(x_i)/\beta_i=\psi(u_i)$, and $S_i=s_i(x_i)/\beta_i$. Further let $D=\sum_i\varphi_i(x_i)=\sum_i\beta_iz_i$ and
\[
y=\min\bigl(\varphi_{e_n}(x_{e_n}),\min_iS_i\bigr),\qquad \varrho=\min(1,s_c(x_c)/D),\qquad I=\min(d,s_{e_1}(x_{e_1})),\qquad Q=\sum_{l=1}^nx_{e_l},
\]
with $\varrho=1$ if $D=0$. In equilibrium $\varphi_i(\xe_i)=\beta_id$, so all parallel links have the same value $u_i=u^{\mathrm e}:=\psi^{-1}(d)$. Every junction inside the chain passes its whole throughput to the next link, so these flows cancel in $\dot Q$, and
\[
\dot Q=I-y,\qquad\dot u_i=y-\varrho z_i,\qquad\dot x_c=\varrho D-\varphi_c(x_c).
\]
The sum of the first two equations is
\begin{equation}\label{eq:id}
\frac{d}{dt}(Q+u_i)=I-\varrho z_i\qquad(i=1,\dots,k).
\end{equation}
The throughput $y$ of $u$, which contains the whole FIFO coupling, has cancelled.

Let $K$ be the $\omega$-limit set of a trajectory. It is compact and invariant, and Lemma~\ref{lem:back} applies to the solutions in $K$ that are defined on $\R$.

\emph{Step 0. On $K$ we have (i) $x_{e_l}\ge\xe_{e_l}$ for all $l$, (ii) $s_c(x_c)\ge C_c>d$, and (iii) $\max_iu_i\ge u^{\mathrm e}$.}

(i) Let $a<\xe_{e_1}$. If $x_{e_1}\le a$, then $s_{e_1}(x_{e_1})\ge C_{e_1}>d$, so the inflow is $d$ and the outflow at most $\varphi_{e_1}(a)<d$. By Lemma~\ref{lem:back}, $x_{e_1}\ge a$ on $K$. As $a<\xe_{e_1}$ is arbitrary, the claim holds for $l=1$. Let it hold for $l-1$. Then $\varphi_{e_{l-1}}\ge d$ on $K$. If $x_{e_l}\le a<\xe_{e_l}$, the inflow $\min(\varphi_{e_{l-1}},s_{e_l})$ is at least $d$ and the outflow at most $\varphi_{e_l}(a)<d$, and Lemma~\ref{lem:back} applies again.

(ii) Let $a>x_c^*$. If $x_c\ge a$, the inflow is at most $s_c(x_c)\le C_c$ and the outflow is at least $\varphi_c(a)>C_c$. So $x_c\le a$ on $K$, hence $x_c\le x_c^*$ and $s_c(x_c)\ge C_c$.

(iii) Let $m_0=\min_K\max_iu_i$ be attained at $p\in K$ and suppose $m_0<u^{\mathrm e}$. Choose $a\in(m_0,u^{\mathrm e})$. At all points of $K$ with $\max_iu_i\le a$ we have $z_j\le\psi(a)<d$ for all $j$, so $D<d<s_c(x_c)$ and $\varrho=1$. Also $x_j<\xe_j<x_j^*$, so $S_j\ge C_j/\beta_j>d$, and $\varphi_{e_n}\ge d$ by (i). Hence $y\ge d$ and $\dot u_j\ge d-\psi(a)>0$ for all $j$. So on the solution through $p$, $\max_iu_i$ was smaller than $m_0$ shortly before, a contradiction.

\emph{Step 1. At a point of $K$ let $i$ maximize $u_i$. Then $\varrho z_i\ge d\ge I$, and $\varrho z_i>d$ if $u_i>u^{\mathrm e}$.} As $\psi$ is increasing, $z_i$ is the largest of the $z_j$ and $D\le z_i$. By Step~0, $u_i\ge u^{\mathrm e}$ and $z_i\ge d$. If $\varrho=1$, then $\varrho z_i=z_i$, and $z_i>d$ if $u_i>u^{\mathrm e}$. If $\varrho<1$, then $\varrho z_i=s_cz_i/D\ge s_c>d$. In this case $D>s_c>d$, so $u_i>u^{\mathrm e}$.

\emph{Step 2.} The function $G=Q+\max_iu_i$ does not increase along solutions in $K$. It is the maximum of the $C^1$ functions $Q+u_i$, so its right derivative is the largest derivative of those that attain the maximum. By \eqref{eq:id} and Step~1 these derivatives are at most $0$.

\emph{Step 3. $\max_KG=Q^{\mathrm e}+u^{\mathrm e}$, where $Q^{\mathrm e}=\sum_l\xe_{e_l}$.} Let the maximum $G^*$ be attained at $p$. On the solution through $p$ we have $G\ge G^*$ for $t\le0$ by Step~2, so $G\equiv G^*$ there. At each $t<0$ the right derivative of $G$ is $0$, so $I=\varrho z_i$ for some $i$ that maximizes $u_i$. By Step~1, $u_i=u^{\mathrm e}$ and $I=d$. So $\max_ju_j=u^{\mathrm e}$ for $t<0$, $Q=G^*-u^{\mathrm e}$ is constant, and $y=I=d$. As $x_j\le\xe_j$, we have $S_j>d$ for all $j$, and $y=d$ forces $\varphi_{e_n}(x_{e_n})=d$, that is, $x_{e_n}=\xe_{e_n}$ for all $t<0$. Then $\dot x_{e_n}=0$, and the inflow of $e_n$ is $d$. If $n>1$, then $s_{e_n}(\xe_{e_n})>d$ gives $\varphi_{e_{n-1}}=d$ and $x_{e_{n-1}}=\xe_{e_{n-1}}$. We go on along the chain and get $Q=Q^{\mathrm e}$ for $t<0$. So $G^*=Q^{\mathrm e}+u^{\mathrm e}$.

\emph{Step 4. $K=\{\xe\}$.} On $K$ we have $Q\ge Q^{\mathrm e}$ and $\max_iu_i\ge u^{\mathrm e}$ by Step~0, and $G\le Q^{\mathrm e}+u^{\mathrm e}$ by Step~3. So there is equality in both. With (i) this gives $x_{e_l}=\xe_{e_l}$ for all $l$, and $\max_iu_i=u^{\mathrm e}$ on $K$. Therefore $D\le d<s_c$, $\varrho=1$, $S_j>d$, $y=\varphi_{e_n}(\xe_{e_n})=d$, and $\dot u_j=d-\psi(u_j)\ge0$ for all $j$. Let $u_j$ attain its minimum over $K$ at $p'$. On the solution through $p'$, $u_j$ is non-decreasing, so it is constant for $t\le0$ and $\psi(u_j)=d$ at $p'$. So $u_j\ge u^{\mathrm e}$ on $K$, hence $u_j\equiv u^{\mathrm e}$ for every $j$. Finally $D=d$ and $\dot x_c=d-\varphi_c(x_c)$ on $K$, and Lemma~\ref{lem:back} in both directions gives $x_c\equiv\xe_c$. So $K=\{\xe\}$, and every trajectory converges to $\xe$.\qed

\begin{remark}
Theorem~\ref{thm:diamond} is not a special case of Theorem~\ref{thm:cert}. Take $n=1$ and two proportional parallel links with $\beta_1<\beta_2$. Their supplies can be chosen such that $h_1<h_2$, since $h_i=\psi(\xi_i/\beta_i)/d$ depends on $\xi_i$, which is free above $\xe_i$. By Corollary~\ref{cor:bundle} no certificate exists, but every trajectory converges.
\end{remark}

\section{Computational and formal verification}\label{sec:lean}

\paragraph{What the computer-assisted proofs rest on.}
The reductions in Sections~\ref{sec:cex} and~\ref{sec:cross} are written proofs. The programs verify the finitely many inequalities listed there. They rest on correct rounding to nearest for double-precision numbers, on the step to the neighbouring double, on the compiler, and on a multiple-precision interval library for the constants and, in Theorem~\ref{thm:cross}, for the exponential function. They are written in Python, and for Theorem~\ref{thm:cex} compiled without any relaxation of floating-point rules. On random input the compiled code returned the same bits as the uncompiled code, and the enclosures of $F$ agreed with an independent implementation of \eqref{eq:ode}. The computation for Theorem~\ref{thm:cex} takes about five minutes on one processor core, that for Theorem~\ref{thm:cross} about one minute. The programs are in the folder \texttt{laif/fifo-network-stability} of \url{https://github.com/ssenge/LAIF}: \texttt{certify1.py} for Theorem~\ref{thm:cex}(b), \texttt{certify\_ramp.py} for (R3) and Theorem~\ref{thm:cex}(a), and \texttt{certify.py} for Theorem~\ref{thm:cross}.

\paragraph{Numerical illustrations.}
Runge-Kutta and Euler integrations with several step sizes reproduce the periodic orbits described above. In the model with unlimited entry storage, an integration over $20$ periods shows a growth of the entry queue by about $0.65$ per period. On $600$ random networks with two to four parallel links, a linear program for \eqref{c1} to \eqref{c3} had a solution exactly when \eqref{eq:bundle} holds. On $30$ random networks as in Theorem~\ref{thm:diamond}, identity \eqref{eq:id} holds up to rounding at $9000$ random states, and the trajectories from four initial states each converge to $\xe$.

\paragraph{Lean.}
Part of the proof of Theorem~\ref{thm:cert} is formalized in Lean~4 (version 4.36.0-rc1, with Mathlib), in the same folder. For an arbitrary finite network the following statements about real numbers are checked; they use only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
\begin{itemize}
\item \texttt{pivot}, \texttt{junction\_term\_le}: inequality \eqref{eq:pivot} for a finite factor $\lambda\ge1$, given $\outt_k=\varphi_k/\lambda$, $\fe_k>0$, and prices that are at least $P^\circ$ where $r_k>\lambda$ and at most $P^\circ$ where $r_k<\lambda$. The theorem \texttt{junction\_term\_nonpos} adds that $T_v\le0$ if $(q_v-P^\circ)E_v\le0$.
\item \texttt{regroup}: the regrouping identity of Step~2, given $\inn_l-\fe_l=\beta_lE_{\tl(l)}$ for all links that are not entries.
\item \texttt{lyap\_nonpos}: $\sum_kp_kF_k\le0$, if in addition all entry terms and all junction terms are at most $0$.
\item \texttt{pivot\_satisfiable}, \texttt{lyap\_nonpos\_satisfiable}: the hypotheses hold in concrete examples in which an excess $\epsilon_k$ and a component $F_k$ are not zero.
\end{itemize}
Not formalized are the case $\lambda=\infty$, the step from \eqref{c1}, \eqref{c2} and \eqref{c3} to the signs of the junction terms (Step~4), the derivative and the limit-set argument (Steps~1 and~5), part (b), the two corollaries, Lemmas~\ref{lem:lip} to~\ref{lem:uniq}, Theorem~\ref{thm:diamond}, and the computer-assisted Theorems~\ref{thm:cex} and~\ref{thm:cross}.

\section{Limits and open questions}

The network $N_1$ uses a small split and links of very different size. To our knowledge it is open how large the spare capacity can be in such an example, and whether a uniform amount of spare capacity, such as $C_l\ge2\fe_l$ on every link, enforces global convergence on acyclic networks. Theorem~\ref{thm:diamond} suggests asking whether all trajectories converge for a single bundle of parallel links with arbitrary demand functions; $N_1$ has a junction in the middle of one branch, and the store on this branch is essential for the behaviour seen there. The conditions of Theorem~\ref{thm:cert} use splits per junction. If the turning ratios depend on the in-link, the regrouping in Step~2 produces a different price for each in-link, and the comparison with a single number no longer works as written. Finally, all positive results give convergence without a rate.

\section*{Use of AI}

The author chose the problems and is responsible for the content.

\end{document}